\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Strict Separation of Interactive Secret-Key Capacity from the Regularized Gohari–Anantharam Bound},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Interactive secret-key agreement for finite sources},
  pdfkeywords={secret-key capacity, intrinsic information, matrix geometric mean, regularization, rank bounds}
}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vct}{vec}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\gm}{\mathbin{\#}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Ccomm}{C_{\mathrm{comm}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\given}{\mid}

\title{Strict Separation of Interactive Secret-Key Capacity\\
  from the Regularized Gohari--Anantharam Bound}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
The Gohari--Anantharam upper bound on interactive secret-key capacity
can be strict even after regularization. We give a rational source
with full support on $3\times3\times4$ letters for which the capacity
is zero and the bound is at least $1/23330816$ bits per sample at
every block length. A second full-support rational source, with twelve
letters per party and three invertible pair tables, has capacity above
$1/2$ and a gap exceeding $2^{-25}$ bits per sample. For every finite
source, successive deletion of coordinates shows that regularization
preserves at least a fraction $1-1/e$ of the one-copy bound. We use
the matrix geometric mean to establish a crossed-affinity inequality
for arbitrary nonnegative local weights on entire words. A change of
measure then bounds capacity by divergence to a certified reference.
For rational sources we obtain computable upper bounds decreasing to a
limit $C_\infty$ strictly below the regularized bound in both
examples. For the first source, commutation on either side forces a
cost above $2^{-59}$ per sample in every dimension. For unrestricted
certificates on this source with sufficiently low cost per sample, the
rank of the reshaped certificate vector grows at least exponentially
with block length. At zero cost the minimum rank on $n$ copies is
exactly $2^n$.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Alice and Bob observe correlated samples and seek to agree on a secret
key by public discussion. An eavesdropper observes the discussion and
correlated side information. The secret-key capacity $S(P)$ is the
largest asymptotic rate at which the terminals can agree on uniform
bits concealed from the eavesdropper.

One converse replaces the eavesdropper's observation by the output of
an auxiliary channel. It bounds capacity by the conditional mutual
information given this output plus a penalty for the channel's
information advantage. We denote the infimum over channels by
$\Psi(P)$ and the infimum per sample over all block lengths by $B(P)$.

Among the bounds of Gohari and Anantharam~\cite[Corollary~2]{GA}, we
study the single-letter bound $S(P)\le\Psi(P)$ in \eqref{eq:aux}.
Conditioning on an auxiliary for an entire block can introduce
dependence across coordinates. Does optimizing over such auxiliaries
make the bound tight? We show that a positive gap can persist
uniformly in the block length.

\begin{theorem}[Strict separation]\label{thm:main}
There is a full-support rational law $P_0$ on $3\times3\times4$ letters
for which
\begin{equation}\label{eq:zero}
 S(P_0)=0,\qquad
 \Psi(P_0)\ge \frac{1}{11665408},\qquad
 B(P_0)\ge \frac{1}{23330816}.
\end{equation}
There is also a full-support rational law $Q$ on $12\times12\times12$
letters with all three pair tables invertible and
\begin{equation}\label{eq:positive}
 G_1(Q)>\tfrac12,\qquad
 S(Q)<I_Q(X:Y)-\tfrac18,\qquad
 B(Q)-S(Q)>2^{-25}.
\end{equation}
Here $G_1$ is the one-sample score defined in Section~\ref{sec:model},
and $G_1\le S$. Grouping independent samples into a single symbol
makes the absolute gap arbitrarily large.
\end{theorem}

For a direct specification, put $N_{st}(x,y)=9216P_0(x,y,s,t)$, with
$x,y=0,1,2$ indexing rows and columns and $s,t\in\{-1,1\}$. The four
integer slices are
\[
\begin{aligned}
 N_{--}&=\begin{pmatrix}193&190&289\\194&193&285\\285&289&386\end{pmatrix},
 & N_{-+}&=\begin{pmatrix}193&258&221\\254&321&289\\225&285&258\end{pmatrix},\\[4pt]
 N_{+-}&=\begin{pmatrix}321&258&285\\254&193&225\\289&221&258\end{pmatrix},
 & N_{++}&=\begin{pmatrix}321&318&225\\322&321&221\\221&225&130\end{pmatrix}.
\end{aligned}
\]
The representation in \eqref{eq:source} separates the symmetric and
skew-symmetric terms in these slices. All four slices share a
symmetric second moment incompatible with any product law. A binary
test detects this discrepancy in the posteriors of any auxiliary that
nearly decouples the terminals. The skew term cancels in the test but
supplies the skew-symmetric part of the matrix product in the
zero-capacity certificate. The two-by-two matrices on each side do not
commute.

The following result extends the one-copy lower bound to all block
lengths.

\begin{theorem}[Universal non-collapse]\label{thm:noncollapse}
For every finite source, with $e$ the base of the natural logarithm,
\begin{equation}\label{eq:noncollapse}
 (1-1/e)\Psi(P)\le B(P)\le\Psi(P).
\end{equation}
The lower bound holds for $\Psi(P^n)/n$ separately for each $n\ge1$.
\end{theorem}

The proof includes the deleted input pairs in the conditioning
variable of a single joint test. The block penalty then bounds the sum
of the remaining one-copy penalties. Section~\ref{sec:deletion} uses
this observation to prove \eqref{eq:noncollapse}.

Sections~\ref{sec:matrix}--\ref{sec:contrast} establish
\eqref{eq:zero}. In Section~\ref{sec:positive} we construct $Q$ by
adjoining an independent degraded source that increases capacity and
the regularized bound equally, then perturbing the product law.
Theorem~\ref{thm:convex} in Section~\ref{sec:convex} gives a second
proof of zero capacity via conditional expectations and convexity of
an entropy difference.

The matrix converse extends to auxiliary channels. Its regularization
$C_\infty$ satisfies $S\le C_\infty\le B$, with $C_\infty(P_0)=0$ and
$C_\infty(Q)<B(Q)$. For rational sources, Section~\ref{sec:effective}
gives rational upper bounds decreasing to $C_\infty$. Requiring
commutation on either side keeps the regularized value above $2^{-59}$
on $P_0$, even if the side varies with block length.
Sections~\ref{sec:comm} and~\ref{sec:rank} quantify this restriction
and derive the rank bound \eqref{eq:rank} for unrestricted
certificates. At zero cost the moments distinguishing $P_0$ from
product laws force a pair of anticommuting matrices at each
coordinate. Thus the tensor construction has minimum rank.
Appendix~\ref{sec:verification} describes the exact arithmetic checks.

\subsection{Relation to earlier bounds}

The intrinsic information of Maurer and Wolf~\cite{MW},
$I(X:Y\mathord{\downarrow} Z)$, is the infimum of $I(X:Y\given J)$
over processings of the observer's symbol. Renner and Wolf~\cite{RW}
separated formation and extraction bounds. The last bound in
Corollary~2 of Gohari's dissertation~\cite[p.~36]{Thesis} allows a
general auxiliary $J$ and charges a one-way key rate as a penalty. The
preceding bound in the same corollary is recursive and retains the
capacity with observer $J$ in place of $I(X:Y\given J)$. Our
separation concerns the explicit minimax expression in Abin and
Gohari~\cite[eq.~(11)]{AG}. In Section~4 they consider its
regularization $B(P)$ and show in~(26) that $B(P)=\Psi(P)$
when $Z$ is a function of $(X,Y)$. Neither $P_0$ nor $Q$ settles the
question posed in Section~4, Conjecture~2, of whether $S(P)<I(X:Y)$
for some binary pair with $Z=X\oplus Y$.

Abin and Gohari~\cite[Remark~2]{AG} suggest that zero capacity
requires an auxiliary $J$ rendering $X$ and $Y$ conditionally
independent, with the channel to $Z$ less noisy than the channel to
$J$. This condition is sufficient. Conditional independence makes the
conditional mutual information zero. The less-noisy comparison holds
for each input prior conditional on a test variable $V$, so the
penalty in \eqref{eq:aux} also vanishes. Pauwels, Gisin and
Renner~\cite{PGR} use such an auxiliary to establish bipartite bound
information. The source $P_0$ disproves necessity. Its capacity is
zero, its intrinsic information is positive, and even the infimum in
\eqref{eq:aux} stays bounded away from zero per sample on every block.

For eavesdropper channels $P_{Z\mid XY}$ of rank at most two on
$\supp P_{XY}$, the Information Theory Collaboration~\cite{ITC}
shows that $S(P)=0$ if and only if $B_1(P)=0$, where $B_1$ is
their notation for the single-letter bound $\Psi$. The channels of
$P_0$ and $Q$ have ranks four and twelve, respectively. Even after
regularization we have $0=S(P_0)=C_\infty(P_0)<B(P_0)$ and
$0<S(Q)\le C_\infty(Q)<B(Q)$.

Gohari, G\"unl\"u and Kramer~\cite{GGK} characterize positive capacity
by a strict crossed-affinity inequality on some block. A single matrix
certificate for the source rules out this strict inequality on every
block. Section~\ref{sec:matrix} gives the precise comparison and shows
how a different reference table yields a quantitative bound even at
positive rates.

Related computational questions arise under communication constraints
and source uncertainty. Boche, Schaefer and Poor~\cite{BSP} study
computability with a single rate-limited forward transmission.
Tavangaran, Boche and Schaefer~\cite{TBS,TBSicc} consider compound
sources with one-way communication and the effect of a rate
constraint. Here the source law is known and public discussion is
unrestricted in rate and number of rounds. Section~\ref{sec:open}
returns to uniform approximation in this model.

\section{Public discussion and auxiliary channels}\label{sec:model}

\subsection{Sources, transcripts and scores}

All alphabets are finite unless otherwise specified. We use logarithms
to base two, writing $\ln$ for the natural logarithm. Write $H$ for
Shannon entropy, $h$ for binary entropy, $I$ for mutual information
and $D(p\Vert q)$ for relative entropy. Total variation is
$\TV(p,q)=\norm{p-q}_1/2$. We write $P^n$ for the product law of $n$
independent copies of $(X,Y,Z)\sim P$, and $X^n,Y^n,Z^n$ for
the respective words.

Alice and Bob have independent private random tapes, independent of
the source. At a node of a finite discussion tree the designated
sender uses the local word, the private tape and the public prefix.
The public transcript $T$ records the complete path. For outputs
$K_A,K_B$ in a set of $2^\ell$ labels, put
\[
 p=\Pr\{K_A\ne K_B\},\qquad
 q=\TV(P_{K_A Z^n T},\mathsf{Unif}_{2^\ell}\otimes P_{Z^nT}).
\]
The capacity $S(P)$ is the supremum of achievable $\liminf_{n\to\infty}
\ell/n$ with both $p$ and $q$ tending to zero. Rates are in bits per
sample. For any finite private output $U$ of Alice define the score
and its supremum by
\[
 g_n(U,T)=H(U\given Z^n,T)-H(U\given Y^n,T),\qquad
 G_n(P)=\sup_{U,T}g_n(U,T).
\]
The supremum includes either direction of discussion, any finite
number of rounds and the empty transcript.

\begin{lemma}[Transcript factorization]\label{lem:rectangle}
For fixed transcript $t$ and output labels $i,j$, the probability of
that path and those labels given the input words $x,y$ factors as
$a_{ti}(x)b_{tj}(y)$ with nonnegative factors. The same assertion
holds at any prefix without output constraints.
\end{lemma}
\begin{proof}
Once the path is fixed, each message constrains only the sender's word
and private tape. The same holds for the final outputs. For given
inputs the admissible tapes thus form a Cartesian product, whose
probability factors by independence. Omitting the output constraints
gives the prefix assertion.
\end{proof}

Hence, given Alice's word and the transcript, her private output is
independent of Bob's word, his tape and any observation generated from
the input pair with fresh randomness. The analogous statement holds
for Bob. Indeed, Alice's conditional label probabilities are
$a_{ti}(x)/\sum_{i'}a_{ti'}(x)$ whenever the denominator is positive.
In particular, Bob's tape gives no further information about Alice's
key given $Y^n,T$. Extending the rules to histories of probability
zero defines the protocol for every input pair, with
$\sum_{t,i,j}a_{ti}(x)b_{tj}(y)=1$.

For a key with errors $p,q$ we have
\[
 g_n(K_A,T)\ge (1-p-q)\ell-h(p)-h(q).
\]
Given Bob's view, revealing the disagreement indicator and, on
disagreement, Alice's key costs at most $h(p)+p\ell$ bits. For
secrecy, we match the common mass of the conditional key law given the
observer's view and the uniform law. This couples Alice's key to a
uniform key independent of the view with mismatch probability $q$.
Revealing the mismatch indicator and, on mismatch, the uniform key
gives $H(K_A\given Z^n,T)\ge\ell-h(q)-q\ell$.

Finite trees also suffice for almost surely terminating discrete
discussions. We can select finitely many complete paths of total
probability at least $1-\eta$. The truncated protocol defaults at the
first exit from their tree. Coupling it with the original changes
disagreement by at most $\eta$ and the secrecy distance by at most
$2\eta$, including the change in the observer's view. We may let
$\eta$ tend to zero with $n$.

\subsection{Amplification by independent repetitions}\label{sec:binning}

\begin{proposition}\label{prop:scores}
For every finite law,
\[
 S(P)=\sup_{n\ge1}G_n(P)/n,\qquad S(P^k)=kS(P)\quad(k\ge1).
\]
\end{proposition}
\begin{proof}
The preceding score bound gives the converse. We include the
achievability proof since it also applies after a change of observer.
For any finite triple $(A,B_0,E)$ with
$r=H(A\given E)-H(A\given B_0)>0$, we fix $0<2\varepsilon<r$. Given
$m$ independent copies, Alice publicly specifies a random function
independent of the observations. It assigns each word independently
and uniformly to a bin indexed by
\[
 l=\lceil m(H(A\given B_0)+\varepsilon)\rceil
\]
bits. Alice announces the bin of $A^m$. Bob lists the words for which
the conditional surprisal $-\log P(a^m\given B_0^m)$ is at most
$m(H(A\given B_0)+\varepsilon/2)$. The list misses the true word with
vanishing probability by the variance bound for an average of
independent finite surprisals. Its size is at most
$2^{m(H(A\mid B_0)+\varepsilon/2)}$, so the union bound gives
collision probability at most $2^{-m\varepsilon/2}$.

For the secrecy analysis we discard, for each realization of $E^m$,
atoms of conditional surprisal below $m(H(A\given E)-\varepsilon/2)$
without renormalizing. By the same variance bound the expected
discarded mass tends to zero. A second independent public random
function assigns independent uniform keys of
$k=\lfloor m(r-2\varepsilon)\rfloor$ bits to the words. Bob applies it
to his decoded word, defaulting on failure. For a fixed view and first
function, let $p_i$ be the mass of a retained word, $c_i$ its bin and
$F(i)$ its key. The deviation from a uniform split of the retained
mass in bin $c$ is
\[
 D_{cu}=\sum_{i:c_i=c}p_i
       \bigl(\mathbf{1}_{\{F(i)=u\}}-2^{-k}\bigr).
\]
Independence across words makes the cross terms vanish, so that
\[
 \E\sum_{c,u}D_{cu}^2
   =(1-2^{-k})\sum_i p_i^2
   \le 2^{-m(H(A\mid E)-\varepsilon/2)} .
\]
By Cauchy--Schwarz, the expected variation for the retained mass satisfies
\[
 \tfrac12\E\sum_{c,u}|D_{cu}|
 \le\tfrac12\sqrt{2^{l+k}\E\sum_{c,u}D_{cu}^2}
 \le\tfrac12\,2^{(1-m\varepsilon/2)/2}.
\]
Restoring the discarded mass increases the variation by at most that
mass. Averaging over the view and both public functions gives
vanishing secrecy error even with both functions known to the
observer. Letting $\varepsilon$ tend to zero gives rate $r$ with
arbitrary slack. A constant output attains rate zero.

Independent repetitions of any fixed tree give $A=U$, $B_0=(Y^n,T)$
and $E=(Z^n,T)$. Thus every positive score is achievable per
repetition, proving $G_n(P)/n\le S(P)$. Finally, each symbol in a
protocol for $P^k$ uses $k$ original samples, and a bounded remainder
may be ignored. Conversely, a protocol for $P$ can be run on multiples
of $k$. This proves the scaling identity.
\end{proof}

\paragraph{Secrecy conventions.}
The entropy rate in~\cite[pp.~23--25]{Thesis} gives the same capacity.
With Alice's per-sample private alphabet $\mathcal M_A$ fixed, at most
$(|\mathcal X||\mathcal M_A|)^n$ labels are possible at each transcript.
For leakage $\delta=I(K_A:Z^n,T)/n$, Fano's inequality given Bob's
view and Lemma~\ref{lem:rectangle} give
\[
 \frac{g_n(K_A,T)}n\ge
 \frac{H(K_A)}n-\delta-\frac{h(p)}n-p\log(|\mathcal X||\mathcal M_A|).
\]
Thus even the limsup of the entropy rates is bounded by
Proposition~\ref{prop:scores} as the errors vanish, before taking
the supremum over finite private alphabets. Conversely, for a fixed
tree each tape selects one of finitely many deterministic local plans.
Independent draws of these plans, one per repetition on each side,
use only the first private symbol of each block. Constant messages
allow alternating turns. We may fix both binning seeds by averaging
the sum of the two errors. With $n$ now the total sample size
and the rate bounded,
$\ell-H(K_A\given Z^n,T)\le h(q)+q\ell=o(n)$ bounds both the entropy
deficit and the leakage, so every positive score per sample is
attainable with arbitrary slack in the older convention.

\subsection{The converse and its regularization}

Write $D=(X,Y)$ for the joint input, distinguishing the variable $D$
from the divergence by its arguments. For a finite auxiliary channel
$P_{J\mid D}$ put
\begin{equation}\label{eq:aux}
\begin{aligned}
 \Delta(J,Z)&=\sup_{U,V}
     \{I(U:J\given V)-I(U:Z\given V)\},\\
 \Psi(P)&=\inf_{J}\{I(X:Y\given J)+\Delta(J,Z)\},\\
 B(P)&=\inf_{n\ge1}\frac{\Psi(P^n)}{n}.
\end{aligned}
\end{equation}
All finite test pairs $(U,V)$ are allowed, drawn by a kernel from
$D$ independently of $(J,Z)$ given $D$. The prior on $D$ is fixed.
Only the two output channels matter. Even if $J$ were drawn from
$(D,Z)$, averaging over $Z$ given $D$ would preserve the objective.
We may therefore draw $J,Z$ independently given $D$. Replacing $U$
by $(U,V)$ imposes the usual one-way Markov chain $V-U-D$ on the
relabelled test without changing either conditional information.
Constant tests give $\Delta\ge0$. A constant auxiliary gives
$\Psi(P)\le I(X:Y)$.

\begin{lemma}[Replacing observations]\label{lem:hybrid}
For independent inputs $D_i$ with respective channel pairs $(J_i,Z_i)$
drawn independently across $i$, any test $(U,V)$ from the whole input
satisfies
\[
 I(U:J^m\given V)-I(U:Z^m\given V)
 \le \sum_{i=1}^m\Delta(J_i,Z_i).
\]
\end{lemma}
\begin{proof}
We replace $Z_i$ by $J_i$ in increasing order. By the chain rule, the
change at step $i$ is $I(U:J_i\given V_i)-I(U:Z_i\given V_i)$, where
$V_i=(V,J_1,\ldots,J_{i-1},Z_{i+1},\ldots,Z_m)$. Averaging over all
other inputs and randomness makes $(U,V_i)$ a test from $D_i$,
conditionally independent of its channel outputs. Summing the bounds
proves the claim.
\end{proof}

\begin{proposition}\label{prop:converse}
The functional $\Psi$ is subadditive on independent products, and
\[
 S(P)\le B(P)=\lim_{n\to\infty}\frac{\Psi(P^n)}n,\qquad
 B(P^k)=kB(P).
\]
\end{proposition}
\begin{proof}
For a product auxiliary the conditional mutual information adds, and
Lemma~\ref{lem:hybrid} bounds the joint penalty by the sum of the
penalties. Taking infima gives subadditivity. Partitioning a long word
into blocks of a fixed length and a bounded remainder shows that the
limit superior of the normalized values is at most the value per
sample at that length. The infimum over lengths therefore equals the
limit. Restriction to multiples of $k$ gives the scaling identity.

For the converse we regard each block as one input. On $m$ independent
blocks, replacing $Z^m$ by $J^m$ in a score costs at most
$m\Delta(J,Z)$ by Lemma~\ref{lem:hybrid} with $V=T$. The new score
satisfies
\[
\begin{aligned}
 H(U\given J^m,T)-H(U\given Y^m,T)
 &\le I(U:Y^m\given J^m,T)\\
 &\le I(X^m:Y^m\given J^m,T)
 \le m I(X:Y\given J).
\end{aligned}
\]
The second inequality follows from Lemma~\ref{lem:rectangle}. For the
last inequality, if Alice sends a message at a prefix $T'$, that
message $F$ is conditionally independent of $Y^m$ given $X^m,J^m,T'$.
By the chain rule, revealing it reduces the conditional mutual
information by $I(F:Y^m\given J^m,T')$. The argument for Bob is
symmetric. Short paths can be padded with constant messages. The
initial information adds over blocks. Proposition~\ref{prop:scores}
thus bounds the capacity of each block by its $\Psi$ value.
Equivalently, the key error estimate applies directly after padding an
incomplete last block.
\end{proof}

\section{The cost of deleting coordinates}\label{sec:deletion}

The posterior given a block auxiliary need not factor across
coordinates. The tests, however, can be chosen independently under the
original product law. This allows us to bound the remaining penalties
after any fixed set of deletions.

\begin{proof}[Proof of Theorem~\ref{thm:noncollapse}]
For a given block length $n$ and an arbitrary channel from $D^n$ to
$J$, let
\[
 \psi=\Psi(P),\qquad c=I(X^n:Y^n\given J),\qquad b=\Delta(J,Z^n).
\]
For a fixed set $F\subseteq\{1,\ldots,n\}$, let $W=(J,D_F)$, where
$D_F$ consists of the input pairs in $F$. For each $i\notin F$,
averaging over the other inputs makes $W$ a one-copy auxiliary for
$D_i$. Denoting its penalty by $b_i=\Delta(W,Z_i)$, we shall show
that
\begin{equation}\label{eq:budget}
 \sum_{i\notin F}b_i\le b.
\end{equation}

For each remaining coordinate we choose a test $(U_i,V_i)$
arbitrarily close to its individual supremum, using independent
randomness across coordinates. The joint test has outputs
$U=(U_i)_{i\notin F}$ and $V=(D_F,(V_i)_{i\notin F})$.
The $U_i$ are independent given $V$, and each test is independent of
$D_F$ before conditioning on $J$. Thus, by subadditivity of
conditional entropy,
\[
\begin{aligned}
 I(U:J\given V)
 &=\sum_{i\notin F}H(U_i\given V_i)-H(U\given J,V)\\
 &\ge\sum_{i\notin F}
     \bigl[H(U_i\given V_i)-H(U_i\given J,D_F,V_i)\bigr]\\
 &=\sum_{i\notin F}I(U_i:J,D_F\given V_i).
\end{aligned}
\]
For the observer the product law gives the identity
$I(U:Z^n\given V)=\sum_{i\notin F} I(U_i:Z_i\given V_i)$. Subtraction
and passage to the individual suprema prove \eqref{eq:budget}.
Including $D_F$ in $V$ avoids an entropy term for the deleted inputs.

With $k$ coordinates left, some $i$ satisfies $b_i\le b/k$. Thus
\[
 I(X_i:Y_i\given W)\ge \max\{0,\psi-b/k\}.
\]
If $A,C$ denote Alice's and Bob's vectors on the other remaining
coordinates, the chain rule gives
\[
\begin{aligned}
 I(X_i,A:Y_i,C\given W)
   &=I(X_i:Y_i\given W)+I(A:Y_i\given W,X_i)\\
   &\quad+I(X_i:C\given W,Y_i)+I(A:C\given W,D_i).
\end{aligned}
\]
Adjoining $i$ to $F$ thus decreases the residual information by at
least the preceding lower bound. The index is chosen before observing
the data and depends only on the law and the current set. Iteration
gives
\begin{equation}\label{eq:deletion}
 c+b\ge b+\sum_{k=1}^{n}\max\{0,\psi-b/k\}.
\end{equation}
If $b=0$ or $b\ge n\psi$, the right side is at least $n\psi$.
Otherwise the right endpoint sum dominates the integral of the
nondecreasing function $(\psi-b/x)_+$ on $[0,n]$, defined as zero at
the origin. Adding $b$ gives
\[
 b+\int_{b/\psi}^n(\psi-b/x)\,dx
 =n\psi-b\ln(n\psi/b)\ge n\psi(1-1/e).
\]
The minimum occurs at $b=n\psi/e$ by differentiation. Taking the
infimum over $J$ proves the lower bound for each block length and
hence for $B(P)$. The upper bound follows by setting $n=1$.
\end{proof}

For \eqref{eq:zero} the weaker factor $1/2$ suffices. Indeed, when
$\psi>0$, each deletion with $k>2b/\psi$ reduces the residual
information by at least $\psi/2$, whence
$c+b\ge b+(\psi/2)(n-2b/\psi)_+\ge n\psi/2$.

\section{A tensorizable matrix converse}\label{sec:matrix}

\subsection{The certificate and its scale}

All certificate matrices are real. We use $A\preceq B$ for the
positive semidefinite order and $A^\top$ for the transpose. The
reference table may have mass less than one. Its scale matters in the
rank argument.

\begin{definition}\label{def:certificate}
A nonnegative table $W(x,y,z)$ has a matrix certificate if there are
symmetric positive semidefinite matrices $K_x$ on $\R^{d_A}$ and
$L_y$ on $\R^{d_B}$, and vectors $v,r_z\in\R^{d_A}\otimes\R^{d_B}$
such that
\begin{equation}\label{eq:cert}
\begin{aligned}
 v^\top r_z &=1 &&\text{for every }z,\\
 \sum_z W(x,y,z)r_zr_z^\top &\preceq K_x\otimes L_y
     &&\text{for every }x,y,\\
 M(x,y)&=v^\top(K_x\otimes L_y)v,\qquad
      \sum_{x,y}M(x,y)=1 .
\end{aligned}
\end{equation}
Both dimensions are finite. We call the $r_z$ readout vectors.
\end{definition}

Evaluating the matrix inequality at $v$ gives
$\sum_z W(x,y,z)\le M(x,y)$, so $W$ is a subprobability table.
Tensoring two certificates gives one for their product after grouping
the factors by terminal. Indeed, if $0\preceq A_i
\preceq B_i$ for $i=1,2$, then
\[
 B_1\otimes B_2-A_1\otimes A_2
  =(B_1-A_1)\otimes B_2+A_1\otimes(B_2-A_2)\succeq0.
\]
By diagonalization, tensor products of positive semidefinite matrices
are positive semidefinite. Both scalar normalizations multiply. The
two sources need not be identical.

\begin{theorem}[Matrix converse]\label{thm:matrix}
For every probability law $P$ and every certificate \eqref{eq:cert}
on its alphabets,
\begin{equation}\label{eq:div}
 S(P)\le D(P\Vert W)
   =\sum_{\omega\in\supp P}P(\omega)\log\frac{P(\omega)}{W(\omega)} .
\end{equation}
A zero of $W$ on $\supp P$ gives infinite divergence. In particular,
a certificate with $W=P$ implies $S(P)=0$.
\end{theorem}

For a fixed transcript, two key values determine two pairs of local
weights. We bound their overlap at the observer by the masses obtained
upon interchanging Bob's weights. Symmetry of the matrix geometric
mean permits this interchange even for noncommuting local matrices.

\subsection{Crossed affinities and the matrix geometric mean}

\begin{lemma}\label{lem:affinity}
For nonnegative functions $a_0,a_1$ on Alice's letters and $b_0,b_1$
on Bob's letters define
\[
 w_{ij}(z)=\sum_{x,y}a_i(x)b_j(y)W(x,y,z),\qquad
 m_{ij}=\sum_{x,y}a_i(x)b_j(y)M(x,y).
\]
Then
\begin{equation}\label{eq:affinity}
 \sum_z\sqrt{w_{00}(z)w_{11}(z)}\le\sqrt{m_{01}m_{10}} .
\end{equation}
In a product application the weights may depend on entire words.
\end{lemma}

\begin{proof}
The proof uses the Pusz--Woronowicz geometric mean~\cite{PW}. Its
characterization as the largest symmetric off-diagonal block is given
in Ando~\cite[Theorem~2]{Ando}. Bhatia~\cite[Theorem~4.1.3]{Bhatia}
gives both the Riccati equation and the block characterization. We
include a short proof for real matrices. For positive definite $A,B$
the mean is
\[
 A\gm B=A^{1/2}\bigl(A^{-1/2}BA^{-1/2}\bigr)^{1/2}A^{1/2}.
\]
All square roots are positive. Conjugating by $A^{-1/2}$ shows
that $A\gm B$ is the unique positive definite solution $G$ of
$GA^{-1}G=B$. Since this equation implies $GB^{-1}G=A$, the mean
is symmetric. Uniqueness also gives the tensor product property.

The extremal property we need is
\[
 T=T^\top,\qquad
 \begin{pmatrix}A&T\\T&B\end{pmatrix}\succeq0
 \quad\Longrightarrow\quad T\preceq A\gm B.
\]
Completing the square yields $TA^{-1}T\preceq B$. With
$S=A^{-1/2}TA^{-1/2}$ and $D=A^{-1/2}(A\gm B)A^{-1/2}$,
we have $S^2\preceq D^2$. If $S\npreceq D$, the largest eigenvalue
$\lambda$ of $D^{-1/2}SD^{-1/2}$ exceeds one. There is then a nonzero
$u$ with $Su=\lambda Du$, contradicting $\norm{Su}^2\le\norm{Du}^2$.
Thus $S\preceq D$. The same completion of squares gives a positive
semidefinite block for $T=A\gm B$.

For the given weights, let $\widehat K_i=\sum_x a_i(x)K_x$ and
$\widehat L_j=\sum_y b_j(y)L_y$, and define
\[
 T=\sum_z\sqrt{w_{00}(z)w_{11}(z)}\,r_zr_z^\top .
\]
The block matrix with diagonals $\widehat K_0\otimes\widehat L_0$,
$\widehat K_1\otimes\widehat L_1$ and off-diagonal $T$ is positive
semidefinite. Indeed, by \eqref{eq:cert}, positive semidefinite
diagonal blocks remain after subtracting the sum of the outer products
of
\[
 \begin{pmatrix}\sqrt{w_{00}(z)}\,r_z\\ \sqrt{w_{11}(z)}\,r_z\end{pmatrix}.
\]
For positive definite local sums, extremality and symmetry give
\[
\begin{aligned}
 T&\preceq(\widehat K_0\gm\widehat K_1)\otimes
                    (\widehat L_0\gm\widehat L_1)\\
  &=(\widehat K_0\otimes\widehat L_1)\gm
                    (\widehat K_1\otimes\widehat L_0)=:G .
\end{aligned}
\]
Thus $G$ is a feasible off-diagonal block for the crossed diagonals.
Restriction to vectors $(\alpha v,\beta v)$ gives a positive
semidefinite two-by-two matrix with diagonal entries $m_{01},m_{10}$.
Nonnegativity of its determinant gives
\[
 v^\top T v\le v^\top Gv\le\sqrt{m_{01}m_{10}}.
\]
The left side equals the affinity since $v^\top r_z=1$. If any local
sum is singular, we add $\varepsilon I$ to all four sums. Both
original diagonal blocks increase, so $T$ remains feasible. The
crossed scalar bounds converge to the desired bounds as
$\varepsilon\downarrow0$.
\end{proof}

\paragraph{Comparison with the positive-rate criterion.}
For $W=P$, marginal domination and equality of total mass imply
$M=P_{XY}$. On $n$ copies, let $a_i=\mathbf{1}_{A_i}$ and
$b_i=\mathbf{1}_{B_i}$ for disjoint nonempty $A_0,A_1\subseteq
\mathcal X^n$ and disjoint nonempty $B_0,B_1\subseteq\mathcal Y^n$.
Then $w_{ij}(z)=\Pr\{X^n\in A_i,Y^n\in B_j,Z^n=z\}$ and
$m_{ij}=\sum_z w_{ij}(z)$. In this notation, Gohari, G\"unl\"u and
Kramer~\cite[Theorem~4(ii) and Remark~1, eq.~(43)]{GGK} show that
$S(P)>0$ if and only if, for some such block and sets,
\[
 \sum_z\sqrt{w_{00}(z)w_{11}(z)}>\sqrt{m_{01}m_{10}} .
\]
For these indicators, \eqref{eq:affinity} is precisely the
complementary inequality. One finite certificate proves it on every
block for arbitrary nonnegative word weights, including overlapping
weights from randomized protocols. The weighted inequality lets us
treat public discussion directly and allow $W\ne P$, even with mass
below one. Sections~\ref{sec:comm} and~\ref{sec:rank} study
commutation and rank restrictions on the certificates.

\subsection{From affinity to arbitrary public discussion}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
We sum the affinities over pairs of key values for any finite protocol
on $n$ samples. For a nonnegative table $Q$, let $q_{tzi}$ be its mass
at transcript $t$, observer word $z$ and agreement on label $i$. In
the notation of Lemma~\ref{lem:rectangle},
\[
 q_{tzi}=\sum_{x,y}a_{ti}(x)b_{ti}(y)Q(x,y,z),\qquad
 F(Q)=\sum_{t,z}\left(\sum_i\sqrt{q_{tzi}}\right)^2.
\]
This functional is nondecreasing entrywise and homogeneous of degree
one. The masses $m_{tij}=\sum_{x,y}a_{ti}(x)b_{tj}(y)M^n(x,y)$
correspond to paths and labels under $M^n$. For $Q=W^n$, marginal
domination bounds the diagonal terms in $F$ by $\sum_{t,i}m_{tii}$ in
total. For $i\ne j$, tensorization and \eqref{eq:affinity} give
\[
 \sum_z\sqrt{q_{tzi}q_{tzj}}
   \le\sqrt{m_{tij}m_{tji}}\le(m_{tij}+m_{tji})/2 .
\]
Summation over ordered pairs counts each crossed mass once, so the
total path mass identity gives
\begin{equation}\label{eq:Fupper}
 F(W^n)\le\sum_{t,i,j}m_{tij}=1.
\end{equation}

Suppose the key alphabet has size $N$ and the key errors are $p,q$
under $P^n$. Here $Q$ denotes the restriction of $P^n$, without
renormalization, to an event on input triples of probability at least
$1-\eta$. If $s_{tz}$ is the full $P^n$ mass at $t,z$, then
\[
 \sum_{t,z,i}\min\{q_{tzi},s_{tz}/N\}\ge 1-q-p-\eta.
\]
For the full masses of Alice's labels this overlap is $1-q$ by
definition of total variation. Disagreements and excluded inputs
remove at most $p+\eta$. Bounding each minimum by the geometric mean
and applying Cauchy--Schwarz over $t,z$ with $\sum_{t,z}s_{tz}=1$
gives
\begin{equation}\label{eq:Flower}
 N\max\{0,1-p-q-\eta\}^2\le F(Q).
\end{equation}

For $d=D(P\Vert W)<\infty$ we use the event
$\log(P^n/W^n)\le n(d+\varepsilon)$ with fixed $\varepsilon>0$. Its
complement has vanishing probability by the variance bound for the
average of independent log ratios, finite on $\supp P$. Then
$Q\le 2^{n(d+\varepsilon)}W^n$ entrywise. By monotonicity and
homogeneity, \eqref{eq:Fupper} and \eqref{eq:Flower} give
\[
 N(1-p-q-\eta)_+^2\le 2^{n(d+\varepsilon)} .
\]
As the errors vanish, the logarithm of the squared factor is $o(n)$.
Taking logarithms, dividing by $n$ and letting
$\varepsilon\downarrow0$ proves the claim. The bound is immediate
for infinite divergence. The truncation argument of
Section~\ref{sec:model} extends it to almost surely terminating
discrete protocols.
\end{proof}

\begin{lemma}[Diagonal reference]\label{lem:diagonal}
Every law $W$ with $X$ and $Y$ independent conditional on $Z$
admits \eqref{eq:cert} with both local families diagonal.
\end{lemma}
\begin{proof}
In a basis $(e_z)_z$ on each side, we assign $K_x,L_y$ diagonal
entries at $z$ equal to $W(z)W(x\given z)$ and $W(y\given z)$,
respectively. With $r_z=e_z\otimes e_z$ and $v=\sum_z r_z$, the tensor
diagonal at $(z,z)$ equals $W(x,y,z)$ by conditional independence. All
other entries are nonnegative. This proves domination and gives
$M=W_{XY}$. Null symbols allow arbitrary conditionals.
\end{proof}

\section{A full-support source with zero capacity}\label{sec:source}

\subsection{The probability table}

Let $d=1/16$ and label the terminal symbols by
\[
 u(0)=(1,0)^\top,\qquad u(1)=(0,1)^\top,\qquad
 u(2)=(-1,-1)^\top .
\]
The observer symbol $z=(s,t)$ consists of two signs. For
$p=u(x)$ and $w=u(y)$ set
\[
\begin{aligned}
 m&=1+d^2p^\top w, &a&=p_1+w_1,\\
 c&=p_1w_2-p_2w_1, &b&=p_2+w_2 .
\end{aligned}
\]
The integer slices in Section~\ref{sec:intro} are given by
\begin{equation}\label{eq:source}
 P_0(x,y,s,t)=\frac{m+2d(sa+tb)-2d^2st\,c}{36}.
\end{equation}
Summing over the signs gives $m/9$. Since the label vectors sum to
zero, both terminal marginals are uniform and the law is normalized.
Summing over $x,y$ gives $1/4$ for each observer symbol. The numerator
is at least $1-2d^2-8d-4d^2>1/3$, so every atom exceeds $1/108$.

\subsection{A certificate in four dimensions}

Two symmetric matrices whose product is skew-symmetric account for
both bilinear terms in \eqref{eq:source}. We work in the basis
\[
 I=\begin{pmatrix}1&0\\0&1\end{pmatrix},\quad
 A=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 C=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 E=AC=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
They form an orthonormal basis for real two-by-two matrices in the
inner product $\tr(H^\top H')/2$. Write
\[
\begin{aligned}
 K(p)&=I+d(p_1A+p_2C), & L(w)&=I+d(w_1A+w_2C),\\
 H&=h_0I+h_1A+h_2C+h_3E, &
 r_{st}(H)&=h_0+\tfrac12(sh_1+th_2+st h_3).
\end{aligned}
\]
Column stacking identifies $H$ with $\vct(H)$ in the order
$00,10,01,11$. In ordinary Euclidean coordinates the functional is
$r_{st}(H)=r_{st}^\top\vct(H)$ with
\[
 v=\vct(I)=(1,0,0,1)^\top,\qquad
 r_{st}=\tfrac14(2+s,t-st,t+st,2-s)^\top,\qquad v^\top r_{st}=1.
\]
By $AC=-CA$ and $A^2=C^2=I$, the eigenvalues are $1\pm d\norm{p}$ for
$K(p)$ and similarly for $L(w)$. All are at least $7/8$. The factors
indexed by $0$ and $1$ on each side do not commute. Direct
multiplication gives
\[
 K(p)L(w)=mI+daA+dbC+d^2cE .
\]
Using $E^2=-I$ in the trace expansion and orthogonality of the four
sign functions, we obtain
\begin{equation}\label{eq:linear}
\begin{aligned}
 9\sum_{s,t}P_0(x,y,s,t)r_{st}(H)
 &=m h_0+da h_1+db h_2-d^2c h_3\\
 &=\tfrac12\tr(K(p)L(w)H).
\end{aligned}
\end{equation}

We next show that for every real $H$,
\begin{equation}\label{eq:quadratic}
 9\sum_{s,t}P_0(x,y,s,t)r_{st}(H)^2
 \le \tfrac12\tr(K(p)H^\top L(w)H).
\end{equation}
The coefficient of $h_0^2$ is $m$ on both sides. For $H'=H-h_0I$, the
two cross terms in the trace agree by transposition and cyclicity.
Including the factor $1/2$, their sum is $h_0\tr(K(p)L(w)H')$, which
is also the cross term on the left by \eqref{eq:linear}. Thus it
suffices to consider $h_0=0$.

With $h_*^2=h_1^2+h_2^2+h_3^2$, Cauchy--Schwarz bounds each squared
readout by $3h_*^2/4$. Since $m\le1+1/128$, the left side is at most
$\tfrac34(1+1/128)h_*^2$. By the local eigenvalue bounds, the right
side is at least $(7/8)^2\tr(H^\top H)/2=(7/8)^2h_*^2$. The latter
coefficient is strictly larger.

For column stacking, the identity
$\vct(H)^\top(K\otimes L)\vct(H)=\tr(KH^\top LH)$ for symmetric
$K,L$ converts \eqref{eq:quadratic} into \eqref{eq:cert} with
\[
 W=P_0,\qquad K_x=K(u(x))/18,\qquad L_y=L(u(y)),\qquad M(x,y)=m/9 .
\]
The last equality follows by setting $H=I$. Hence
Theorem~\ref{thm:matrix} gives $S(P_0)=0$. The sign of the
determinant term in \eqref{eq:source} is due to the square of the
skew-symmetric matrix $E$ in \eqref{eq:linear}.

\section{A test against every auxiliary channel}\label{sec:contrast}

Although the matrix certificate has zero cost, the objective in
\eqref{eq:aux} is bounded away from zero. Our test detects the
symmetric moment and cancels the skew term used in the certificate.

\subsection{A moment shared by the observer slices}

The dual labels are
\[
 f(0)=(2,-1)^\top,\qquad f(1)=(-1,2)^\top,\qquad f(2)=(-1,-1)^\top.
\]
These satisfy $\sum_x f(x)=0$ and $\frac13\sum_x f(x)u(x)^\top=I$. We
define the centered symmetric product by
\[
 \Phi(x,y)=\tfrac12\bigl(f(x)f(y)^\top+f(y)f(x)^\top\bigr)-d^2I .
\]
Each entry has absolute value at most four. We claim that
\begin{equation}\label{eq:moment}
 \E_{P_0}[\Phi(X,Y)\given Z]=0 .
\end{equation}
Indeed, for fixed $s,t$, the density relative to two independent
uniform terminal letters is the numerator in \eqref{eq:source}.
In the expectation of $f(x)f(y)^\top$, the constant and the terms
linear in either label vanish. The dot product contributes $d^2 I$
by duality. The determinant contributes $-2d^2st E$, which vanishes
upon symmetrization.

For an independent pair, the symmetric moment before subtraction of
$d^2I$ has zero quadratic form in every direction perpendicular to
$\E f(X)$. Thus no product law has the moment in \eqref{eq:moment}.
In particular, the real linear span of the observer slices contains
no nonzero nonnegative rank-one table. Normalizing such a table
would, by linearity, give a product law with zero mean contrast.
Hence even signed linear combinations cannot yield independent
slices, regardless of the number of output columns. Each channel
matrix from a single terminal to the observer has three rows and
four nonnull columns, so neither maps row vectors onto $\R^4$.

\subsection{A quantitative posterior inequality}

For any law $q$ of the input pair, let $R(q)=\E_q\Phi$ and
$i(q)=I_q(X:Y)$. We choose a unit vector $h$ perpendicular to
$\E_q f(X)$, allowing any unit vector if the mean is zero.
Under $q_Xq_Y$ the product $(h^\top f(x))(h^\top f(y))$ has mean
zero. Its absolute value is at most five since $\norm{f(x)}^2\le5$.
Comparing its expectations under the product law and $q$ gives
\begin{equation}\label{eq:posterior}
 d^2\le \norm{R(q)}_{\mathrm F}+5\norm{q-q_Xq_Y}_1
      \le \norm{R(q)}_{\mathrm F}+\sqrt{50\,i(q)} ,
\end{equation}
where $\norm{\cdot}_{\mathrm F}$ denotes the Frobenius norm.
The first inequality uses $|h^\top R(q)h|\le\norm{R(q)}_{\mathrm F}$.

For the second inequality we use $D(p\Vert r)\ge\norm{p-r}_1^2/2$ in
bits. By the chain rule, merging symbols according to the sign of
$p-r$ cannot increase divergence. The binary probabilities differ by
$\norm{p-r}_1/2$. At fixed second argument the binary divergence in
natural units has second derivative $1/[x(1-x)]\ge4$ in the first
argument. Its value and first derivative vanish at equality.
Integration gives twice the squared variation as a lower bound.
Division by $\ln 2$ strengthens it. Endpoints follow by limits.

\subsection{One binary test with a public index}

The same test works for every auxiliary. Its public index $V$ is a
uniform ordered pair $(i,j)\in\{1,2\}^2$ independent of the source.
Given $D,V$, the test generates $U\in\{-1,1\}$ with mean
$\Phi_{ij}(D)/4$. By \eqref{eq:moment}, $U$ is fair and independent of
$Z$ given $V$. For any $J$, let $q_j=P_{D\mid J=j}$. Given $J,V$, the
sign has mean $R(q_J)_V/4$. The $\ell^1$ distance of a sign law from
the fair law equals the absolute value of its mean. The divergence
bound therefore gives
\begin{equation}\label{eq:test}
 \Delta(J,Z)\ge I(U:J\given V)
 \ge \frac{\E\norm{R(q_J)}_{\mathrm F}^2}{128}.
\end{equation}
The denominator $2\cdot4^2\cdot4$ includes the average over the four
entries. Cauchy--Schwarz in \eqref{eq:posterior} with coefficient
vector $(\sqrt{128},\sqrt{50})$ gives
\[
 d^4\le(128+50)\left(\frac{\norm{R(q)}_{\mathrm F}^2}{128}+i(q)\right).
\]
Averaging over $J$, using \eqref{eq:test} and taking the infimum
over auxiliaries, we obtain
\[
 \Psi(P_0)\ge d^4/178=1/11665408 .
\]
Together with Theorem~\ref{thm:noncollapse} and the matrix
certificate, this proves \eqref{eq:zero}. For every processing $J$
of $Z$, data processing gives $\Delta(J,Z)=0$. Thus the same
positive lower bound holds for intrinsic information. More
generally, no auxiliary that renders the terminals conditionally
independent can have zero test penalty.

\section{A positive-rate separation with invertible pair tables}\label{sec:positive}

Adjoining a positive-rate source raises both sides of the separation.
Applying \eqref{eq:noncollapse} to the product would lose a fraction
of the added rate much larger than the gap in \eqref{eq:zero}. For a
degraded source we can account for the full increase under
regularization.

\subsection{Adding a degraded source}

Let $R$ be the law of $(A,B_0,E)$ with $A$ and $E$ conditionally
independent given $B_0$. We distinguish Bob's symbol $B_0$ from the
functional $B$. Put
\[
 r=H(A\given E)-H(A\given B_0)=I(A:B_0\given E).
\]
\begin{proposition}\label{prop:shift}
For any independent source $P$,
\begin{equation}\label{eq:shift}
 \Psi(P\otimes R)=\Psi(P)+r,\qquad B(P\otimes R)=B(P)+r .
\end{equation}
For the source of \eqref{eq:source} one also has
\begin{equation}\label{eq:exact}
 S(P_0\otimes R)=r .
\end{equation}
\end{proposition}

\begin{proof}
For the upper bound on $\Psi$, subadditivity suffices since an
auxiliary with the observer channel of $R$ incurs zero penalty.
For the reverse inequality, let $J$ be any joint auxiliary generated
from $X,Y,A,B_0$. By the chain rule,
\[
\begin{aligned}
 I(X,A:Y,B_0\given J)
 &\ge I(A:B_0\given J)+I(X:Y\given A,J)\\
 &\ge H(A\given J)-H(A\given B_0)+I(X:Y\given A,J).
\end{aligned}
\]
The terms omitted in the first inequality are $I(A:Y\given B_0,J)$ and
$I(X:B_0\given A,Y,J)$. We extend any test $(U,V)$ from $X,Y$ alone to
a joint test with first output $(A,U)$ and conditioning variable $V$.
Independence of the sources gives
\[
\begin{aligned}
 \Delta(J,(Z,E))
 &\ge I(A,U:J\given V)-I(A,U:Z,E\given V)\\
 &=H(A\given E)-H(A\given J,V)\\
 &\quad+I(U:J,A\given V)-I(U:Z\given V).
\end{aligned}
\]
Here $I(U:A\given V)=0$ and the observer term splits as
$I(A:E)+I(U:Z\given V)$. Upon adding the two bounds we can drop
the nonnegative difference $H(A\given J)-H(A\given J,V)$.
Averaging over the independent source makes $(J,A)$ an auxiliary
for $P$. Taking the supremum over tests and the infimum over $J$
proves the reverse inequality for $\Psi$. The identity applied to
$P^n,R^n$ has shift $nr$, yielding the formula for $B$.

For the operational upper bound we use the reference law
\[
 R'(a,b,e)=R_E(e)R_{A\mid E}(a\mid e)R_{B_0\mid E}(b\mid e).
\]
By Lemma~\ref{lem:diagonal} and Section~\ref{sec:source}, the
product $W=P_0\otimes R'$ admits a certificate. The divergence
from the true law to this reference is
\[
 D(P_0\otimes R\Vert W)=D(R\Vert R')=I(A:B_0\given E)=r.
\]
Theorem~\ref{thm:matrix} gives the upper bound. Alice's private output
$A$ with no discussion has score $r$. The binning argument of
Section~\ref{sec:binning} attains it with arbitrary slack since the
independent $P_0$ observations affect neither error.
\end{proof}

\subsection{An explicit law on twelve letters}

The low bit of $A$ is fair. An independent flip with probability
$1/64$ gives the low bit of $B_0$. The high bits of $A,B_0$ are
independent fresh fair bits. After a further independent flip of the
low bit of $B_0$ with probability $1/4$, a zero gives $E=0$ and a
one is split fairly between $E=1$ and $E=2$. This defines a
full-support law $R$ on $4\times4\times3$ letters. The crossover
from Alice's low bit to the bit encoded by $E$ is $33/128$.
The two relevant entropy differences are therefore
\[
\begin{aligned}
 r&=h(33/128)-h(1/64)>5/8,\\
 I(A:B_0)-r&=1-h(33/128)>5/32.
\end{aligned}
\]
These bounds use $h(1/64)<1/8$ and $3/4<h(33/128)<27/32$.
All three comparisons reduce to integer arithmetic. Indeed, for
integers $0<a<b$, $c\ge0$, $d'>0$, multiplying the entropy
difference by $bd'$ and exponentiating to base two shows that
$h(a/b)-c/d'$ has the same sign as
\[
 b^{bd'}-2^{bc}a^{ad'}(b-a)^{(b-a)d'}.
\]
The accompanying program checks all three comparisons.

Set $P_+=P_0\otimes R$. Each terminal has $3\cdot4$ symbols and
the observer has $4\cdot3$. Equations~\eqref{eq:zero},
\eqref{eq:shift} and \eqref{eq:exact}, together with the score of
$A$, give
\begin{equation}\label{eq:plus}
 G_1(P_+)=S(P_+)=r,\qquad B(P_+)\ge r+1/23330816.
\end{equation}
It remains to make all three pair tables invertible while
preserving the gap.

\subsection{A perturbation bound uniform in the block length}\label{sec:continuity}

\begin{lemma}\label{lem:continuity}
For two laws $P,Q$ on the twelve-letter alphabets with
$\TV(P,Q)\le\tau\le1/6$, put $\omega=h(3\tau)+3\tau\log 144$.
Then
\[
 |\Psi(P^n)-\Psi(Q^n)|\le4n\omega,\qquad |B(P)-B(Q)|\le4\omega.
\]
The bound $4\omega$ also applies to changes of $I(X:Y)$ and of
$H(A\given Z)-H(A\given Y)$ for any fixed function $A$ of $X$.
\end{lemma}
\begin{proof}
We couple the inputs before the observations. Matching the common mass
of $D_P,D_Q$ gives mismatch probability at most $\tau$. Given both
inputs, the observer symbols follow their respective channels, with
maximal agreement when the inputs coincide. For masses $a,b$ and
conditional laws $p,q$ at a common input,
\[
 \min(a,b)\norm{p-q}_1\le\norm{ap-bq}_1+|a-b|.
\]
Summing and dividing by two bounds the additional mismatch probability
on matched inputs by $2\tau$. Thus the observer mismatch probability
is at most $3\tau$. The same bound covers a change of either input or
observation, hence also of $(A,Z)$. Null inputs require no further
coupling. We repeat the coupling independently at all $n$ positions.

Averaging over the coupling transfers auxiliaries and tests in
opposite directions. Any auxiliary $J$ for $Q^n$ drawn from $D_Q^n$
with fresh randomness induces an auxiliary for $P^n$. Conversely, any
test $(U,V)$ drawn from $D_P^n$ with independent randomness induces a
test for $Q^n$. Given both inputs, each observer marginal depends only
on its own input. Thus the requisite conditional independences hold in
both directions, and the law of $U,V,J$ is unchanged.

For coupled letters on $l$ symbols with mismatch probability $t$,
revealing the mismatch bounds either conditional entropy by
$h(t)+t\log l$. For words the bounds add over positions. Here
$l\le144$ for input pairs and all other letters compared, and
$t\le3\tau\le1/2$. For coupled words $F,F'$ and common conditioning
$C$, adjoining the other word in each direction gives
\[
 |H(F\given C)-H(F'\given C)|
 \le\max\{H(F\given F'),H(F'\given F)\}\le n\omega.
\]
The bound also holds for $|H(U\given C,F)-H(U\given C,F')|$. Indeed,
when we condition on both words, each decrease in entropy is at most
the conditional entropy of the added word.

Expanding $I(X^n:Y^n\given J)$ into three entropies gives a change of
at most $3n\omega$. In $H(U\given V,Z^n)-H(U\given V,J)$ only the
first term changes, by at most $n\omega$. Taking the supremum over $P$
tests and the infimum over $Q$ auxiliaries gives one direction.
Interchanging $P,Q$ gives the other. Dividing by $n$ and taking infima
proves the bound for $B$. The same estimates cover the three entropies
in mutual information and the four joint or marginal entropies in the
fixed score.
\end{proof}

\subsection{A full-support rational perturbation}

Encode Alice's symbol as $4x+A$, Bob's as $4y+B_0$, and the
observer's as $3z+E$. The low bit has place value one. Number
$(-,-),(-,+),(+,-),(+,+)$ from zero in this order. Let $L$ put
mass $1/12$ on each triple $(i,i,i)$ for $0\le i<12$. Define
\begin{equation}\label{eq:Q}
 \tau=2^{-60},\qquad Q=(1-\tau)P_++\tau L .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The mixture is rational and has full support. To prove
invertibility, let $N=36\cdot256\cdot4096$. Every atom of $P_+$
is a multiple of $1/N$ since \eqref{eq:source} has denominator
$36\cdot256$ and the denominator in the bit construction divides
$8\cdot64\cdot4\cdot2=4096$. For any pair table $T$ of $P_+$,
multiplying the corresponding table of $Q$ by $N2^{60}$ gives
the integer matrix
\[
 (2^{60}-1)NT+(N/12)I .
\]
Since $5$ divides $2^{60}-1$ and is coprime to $N$, the determinant is
congruent to the nonzero residue $(N/12)^{12}$ modulo five. This holds
for all three pairs. The accompanying program also evaluates the
determinants directly.

Each atom of the fixed reference $W=P_0\otimes R'$ exceeds $2^{-15}$.
Indeed, each $E$ mass is at least $1/4$ and each conditional
probability of $A$ or $B_0$ given $E$ is at least $1/8$. Thus
$R'\ge1/256$ entrywise, and $P_0>1/108$. Convexity of $t\log t$
implies convexity of divergence in its first argument, so the matrix
converse gives
\[
 S(Q)\le D(Q\Vert W)\le(1-\tau)r+\tau D(L\Vert W)
       \le(1-\tau)r+15\tau.
\]
The total variation distance from $P_+$ is at most $\tau$.
The inequalities $-(1-t)\ln(1-t)\le t$ and $\ln 2>1/2$ imply
$h(t)\le t(\log(1/t)+2)$ for $0<t<1$. Consequently,
\[
 4\omega\le12\tau(60+2+8)<2^{-48},\qquad 15\tau<2^{-48}.
\]
We now apply Lemma~\ref{lem:continuity} to \eqref{eq:plus}, using
the fixed output $A$ to lower-bound $G_1(Q)$. By additivity of
mutual information over the two independent components of $P_+$,
we obtain
\[
\begin{aligned}
 r-2^{-48}&<G_1(Q)\le S(Q)<r+2^{-48},\\
 B(Q)-S(Q)&>1/23330816-2\cdot2^{-48}>2^{-25},\\
 I_Q(X:Y)-S(Q)&>5/32-2\cdot2^{-48}>1/8 .
\end{aligned}
\]
Here $X,Y$ denote the entire encoded inputs. Since $r>5/8$, these
inequalities prove \eqref{eq:positive}. By Propositions~\ref{prop:scores}
and~\ref{prop:converse}, grouping $k$ independent copies multiplies
the gap by $k$.
\end{proof}

All three inequalities in \eqref{eq:positive} hold with strict slack.
The fixed-output score, mutual information, divergence to the fixed
positive reference and $B$ are continuous here. Full support and
invertibility persist locally. Thus the separations hold throughout an
open neighborhood of $Q$ without assuming continuity of $S$.

\section{An independent zero-rate proof by conditional expectations}\label{sec:convex}

The two moment relations also yield a direct comparison of conditional
expectations for arbitrary filters on entire words. This proof of zero
capacity uses neither the geometric mean nor the affinity inequality.

\begin{theorem}\label{thm:convex}
For $P_0$, every finite discussion tree on any number $n$ of samples
has nonpositive score for every private output of Alice. In particular
$G_n(P_0)=0$ for all $n$.
\end{theorem}
\begin{proof}
We first extend the moment relations to length $n$. For words $x,y,z$,
let $K_x,L_y$ be tensor products of the factors in
Section~\ref{sec:source}, including $1/18$ on Alice's side in each
coordinate. The tensor product $r_z(H)$ of the readout functionals
acts on real matrices of order $2^n$, with indices grouped
accordingly. Multiplying \eqref{eq:linear} on simple tensors and
extending by linearity gives
\[
 \sum_z P_0^n(x,y,z)r_z(H)=\tr(K_x L_y H),\qquad
 M^n(x,y)=\tr(K_xL_y).
\]
Tensoring the positive semidefinite inequalities underlying
\eqref{eq:quadratic} before evaluating them gives, for every $H$,
\[
 \sum_z P_0^n(x,y,z)r_z(H)^2\le\tr(K_x H^\top L_y H).
\]
In particular, $H$ need not be a simple tensor.

For any nonnegative weight $b(y)$ that is not identically zero and any
real function $g(y)$, let
\[
 C=\sum_y b(y)L_y,\qquad D=\sum_y b(y)g(y)L_y,\qquad H=C^{-1}D .
\]
Positive definiteness of each $L_y$ ensures that $C$ is invertible.
Expanding $\sum_y b(y)(g(y)I-H)^\top L_y(g(y)I-H)\succeq0$ and
using $CH=D$, we obtain
\[
 H^\top C H=DC^{-1}D\preceq\sum_y b(y)g(y)^2L_y .
\]
Hence for $h(z)=r_z(H)$ the linear identity and the quadratic
inequality give, separately for every $x$,
\[
\begin{aligned}
 \sum_{y,z}b(y)P_0^n(x,y,z)h(z)
   &=\tr(K_x CH)=\sum_y b(y)M^n(x,y)g(y),\\
 \sum_{y,z}b(y)P_0^n(x,y,z)h(z)^2
   &\le\tr(K_x H^\top C H)\le\sum_y b(y)M^n(x,y)g(y)^2.
\end{aligned}
\]

For any nonzero nonnegative weight $a(x)$ we normalize
$a(x)b(y)P_0^n(x,y,z)$ and denote the words under this tilted law by
$X,Y,Z$. For every real $f(x)$ we have $\E[fg]=\E[fh]$ and
$\E[h^2]\le\E[g^2]$. With $g=\E[f\given Y]$, Cauchy--Schwarz gives
\[
 \norm{g}_2^2=\E[fg]=\E[\E[f\given Z]h]
 \le\norm{\E[f\given Z]}_2\norm{g}_2.
\]
It follows, also for $g=0$, that
\[
 \norm{\E[f\given Y]}_2\le\norm{\E[f\given Z]}_2.
\]

For fixed $b$, the channels from $X$ to $Y,Z$ do not depend on the
choice of the other weight. Varying $a$ realizes every prior on $X$
since $\sum_y b(y)M^n(x,y)>0$ for every $x$. We denote these channels
by row-stochastic matrices $\mathcal K,\mathcal L$. In the interior of
the prior simplex, for any tangent vector $d$ with $\sum_x d(x)=0$,
differentiation of $\varphi(p)=H(p\mathcal K)-H(p\mathcal L)$ gives
\[
 (\ln2)\left.\frac{d^2}{dt^2}\varphi(p+td)\right|_{t=0}
  =\sum_z\frac{(d\mathcal L)_z^2}{(p\mathcal L)_z}
   -\sum_y\frac{(d\mathcal K)_y^2}{(p\mathcal K)_y}.
\]
Here identically zero columns are omitted. For $f(x)=d(x)/p(x)$ the
sums are the squared norms of the conditional expectations given $Z$
and $Y$, respectively. Their difference is nonnegative. Hence
$\varphi$ is convex, also on the boundary by continuity.

By Lemma~\ref{lem:rectangle}, each transcript of positive probability
induces such a tilted law, with Alice's output $U$ generated by a
kernel from $X$. If $p_u$ is the posterior of $X$ given $U=u$ on this
branch, the branch score is
\[
 I(U:Y)-I(U:Z)
  =\varphi(p)-\sum_u\Pr\{U=u\}\varphi(p_u)\le0
\]
by convexity. Averaging over transcripts gives a nonpositive
score. A constant output attains zero, so $G_n(P_0)=0$.
Proposition~\ref{prop:scores} now gives $S(P_0)=0$.
\end{proof}

\section{A sharper sequence of computable upper bounds}\label{sec:effective}

The product reference for $Q$ suggests combining the two converses. We
change the observer at the cost of the test penalty and compare the
new law with a certified reference. A conditional product recovers the
original bound. Other references can improve it strictly.

\subsection{An auxiliary channel and a certified reference}

For any finite channel $D\to O$ let $P^O$ denote the induced law
of $(X,Y,O)$. Let $W$ range over nonnegative tables on these
alphabets admitting \eqref{eq:cert}, with $o$ in place of $z$. Define
\begin{equation}\tag{A}\label{eq:combined}
\begin{aligned}
 C(P)&=\inf_{O,W}\{D(P^O\Vert W)+\Delta(O,Z)\},\\
 C_\infty(P)&=\inf_{n\ge1}\frac{C(P^n)}{n}.
\end{aligned}
\end{equation}
The infimum includes the certificates in all finite dimensions.
The channel, the reference and the dimensions may change with $n$.

\begin{theorem}\label{thm:combined}
For every finite source,
\[
 S(P)\le C_\infty(P)=\lim_{n\to\infty}\frac{C(P^n)}n\le B(P).
\]
In particular $C_\infty(P_0)=0$ and
$C_\infty(P_0\otimes R)=r$ for every degraded $R$ in
Proposition~\ref{prop:shift}. On $Q$ one has
$B(Q)-C_\infty(Q)>2^{-25}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:hybrid}, the score on $m$ copies is at most the
score with $O^m$ plus $m\Delta(O,Z)$. The replacement score is at most
$m S(P^O)$ by Proposition~\ref{prop:scores}. We apply
Theorem~\ref{thm:matrix}, take the supremum over protocols and then
the infimum over candidates. Treating each block as a single symbol
gives $S(P)\le C_\infty(P)$.

For each auxiliary $O$ in \eqref{eq:aux} we use the reference
\[
 W(x,y,o)=P^O(o)P^O(x\given o)P^O(y\given o).
\]
Lemma~\ref{lem:diagonal} certifies this table, and the divergence to
it is $I(X:Y\given O)$. Hence $C\le\Psi$ on every block. Products of
certificates, additivity of divergence on products and
Lemma~\ref{lem:hybrid} give subadditivity of $C$. The
bounded-remainder argument for $B$ yields the limit.

When $O$ has the original observer channel, the penalty vanishes
and we recover \eqref{eq:div}. The references constructed earlier
therefore give equality with capacity for $P_0$ and $P_0\otimes R$.
For $Q$, the fixed reference gives
$C_\infty(Q)\le D(Q\Vert P_0\otimes R')<r+2^{-48}$. Together with
$B(Q)>r+1/23330816-2^{-48}$, this proves the strict improvement.
In fact, with $\tau$ from \eqref{eq:Q} and $\omega$ from
Lemma~\ref{lem:continuity}, the score and reference give
\[
 r-4\omega\le S(Q)\le C_\infty(Q)\le(1-\tau)r+15\tau .
\]
The width of this interval is at most $4\omega+15\tau<2^{-47}$.
\end{proof}

\subsection{Effective evaluation of the penalty}\label{sec:penalty}

\begin{lemma}\label{lem:cardinal}
If the input $D$ has $d$ positive letters then alphabets of size
$d+1$ each suffice for $U,V$ in \eqref{eq:aux}. At fixed finite
channel sizes the penalty is continuous, and for rational data it
can be enclosed in rational intervals of arbitrarily small prescribed
width.
\end{lemma}
\begin{proof}
We reduce the test alphabets successively. For the given channels let
$\phi(q)=H(qP_{O\mid D})
-H(qP_{Z\mid D})$ for an input law $q$. At each $v$ the objective is
\[
 \phi(q_v)-\sum_u P(u\given v)\phi(q_{uv}),
 \qquad q_v=P_{D\mid v},\quad q_{uv}=P_{D\mid u,v}.
\]
We preserve the first $d-1$ coordinates of the mean posterior and the
mean of $\phi(q_{uv})$ over $u$. These are $d$ coordinates. Among more
than $d+1$ points an affine dependence lets us vary the weights,
preserving their sum and these means, until one weight vanishes.
Iteration leaves at most $d+1$ points. The same reduction over $v$
preserves the prior and the mean objective. We reuse the $U$ labels
across values of $V$. Bayes' rule gives the test kernel on positive
input letters, with arbitrary unused rows. Replacing $d$ by the full
alphabet size gives a common bound even as the support varies.

The maximum now ranges over a compact product of row simplices. The
objective is continuous as a linear combination of finite joint and
marginal entropies. If each test channel row changes by at most $t$ in
total variation, so does every induced law. For each entropy on $l$
letters, the coupling in Lemma~\ref{lem:continuity} bounds the error
by $h(t)+t\log l$ when $t\le1/2$. These bounds also give continuity in
the observer channels.

In each row of size $s$ we round the first $s-1$ entries down to
multiples of $1/N$ and assign the remainder to the last entry. The
variation is at most $(s-1)/N$. Finite search on this mesh gives
certified lower and upper bounds after adding the entropy errors to
the upper estimate.

For rational evaluation of the logarithms, scaling by powers of two
reduces any positive rational argument to $x\in[1,2]$. With
$u=(x-1)/(x+1)$, we have
\[
 \ln x=2\sum_{k=0}^\infty\frac{u^{2k+1}}{2k+1},\qquad
 0\le 2\sum_{k=m}^\infty\frac{u^{2k+1}}{2k+1}
 \le \frac{2u^{2m+1}}{(2m+1)(1-u^2)} .
\]
The expansion follows by integrating the geometric series for
$1/(1-u^2)$. At $x=2$ the same series bounds $\ln 2$ away from
zero after the first term. Division gives logarithms to base two.
Zero probabilities contribute zero to entropy.
\end{proof}

\subsection{Enumerating finite certificates}

\begin{theorem}\label{thm:effective}
Uniformly from a rational law $P$ one can compute a nonincreasing
sequence of rational upper bounds on $S(P)$ with limit $C_\infty(P)$.
\end{theorem}
\begin{proof}
We first prove density of rational candidates. For any finite real
candidate of finite cost at any block length, we approximate the
channel by rational channels on the same row faces, preserving the
supports of the channel and $W$. The matrix inequalities may be tight
in some directions. Before restoring normalization we add
$\varepsilon I$ to each local matrix on both sides, increasing each
right side by
\[
 \varepsilon(K_x\otimes I+I\otimes L_y)+\varepsilon^2 I
 \succeq\varepsilon^2 I.
\]
The local factors are now positive definite. We approximate them by
rational symmetric matrices and $W,v,r_o$ by rational data. For the
perturbed vectors, $r_o\leftarrow r_o/(v^\top r_o)$ restores each
readout identity. For sufficiently small perturbations all
denominators are positive and the finitely many strict matrix
inequalities persist.

For the new data let $\lambda=\sum_{x,y}v^\top(K_x\otimes L_y)v$.
Dividing all Alice factors and $W$ by $\lambda>0$ scales both sides
equally and restores normalization exactly. Choosing first a small
$\varepsilon$ and then sufficiently accurate rational approximations
makes $\lambda$ arbitrarily close to one and the data arbitrarily
close to the original candidate. Fixed supports ensure continuity of
the finite divergence, and Lemma~\ref{lem:cardinal} gives continuity
of the penalty.

We enumerate all block lengths, channel sizes, dimensions, supports
and rational data. After clearing denominators, the linear
identities, normalization and all principal minors can be checked
by integer arithmetic. For a real symmetric matrix, nonnegativity
of all principal minors suffices for positive semidefiniteness.
Indeed, the coefficients of $\det(tI+A)$ are sums of principal
minors, with leading coefficient one. Thus there is no positive
root and hence no negative eigenvalue. Necessity follows by
restriction. We discard candidates of infinite divergence.

For each remaining candidate, the logarithm and mesh bounds give
rational upper estimates of the normalized objective. Enumerating
candidate descriptions together with precision requests allows us
to revisit every finite description to arbitrary accuracy. The
initial integer bound
$\lceil\log\min\{|\mathcal X|,|\mathcal Y|\}\rceil$ is obtained
by integer comparisons with powers of two. We retain the running
minimum. Every term bounds $C_\infty(P)$ from above, and density
of rational candidates together with successive refinement gives
convergence to the infimum.
\end{proof}

Thus $C_\infty$ is upper semicomputable. The argument requires
neither a dimension cutoff nor attainment of the infimum. It gives
no general stopping criterion for approximating $C_\infty$ to a
prescribed accuracy.

\section{An obstruction for commuting matrices}\label{sec:comm}

The diagonal reference recovers the auxiliary-channel bound. The
certificate for $P_0$ uses noncommuting matrices on both sides. If
even one family commutes, a common eigenbasis gives a mixture of
product laws on pairs of words. The test of Section~\ref{sec:contrast}
then rules out a low-cost reference.

Define $\Ccomm(P)$ by restricting \eqref{eq:combined} to certificates
in which all Alice factors commute or all Bob factors commute. Set
\[
 \Ccomm^\infty(P)=\inf_{n\ge1}\frac{\Ccomm(P^n)}n .
\]
The commuting side may change with the block length or the candidate.
The infimum convention requires no assertion of subadditivity for
this union of two classes.

\begin{theorem}[Commuting obstruction]\label{thm:comm}
At every block length $n$, every such certificate for the objective
in \eqref{eq:combined} on $P_0^n$ has cost at least $n\gamma$, where
\begin{equation}\tag{B}\label{eq:floor}
 \Ccomm^\infty(P_0)\ge\gamma=\frac{b^2}{4+2b}>2^{-59},
 \qquad b=2^{-28}.
\end{equation}
The bound is uniform in the auxiliary channel and all real matrix
dimensions.
\end{theorem}

\subsection{Compression to conditionally independent words}

For fixed $n$, a channel $O$ and a reference $W$ in
\eqref{eq:combined}, we use $x,y$ for words and set $d=(x,y)$.
Suppose first that Alice's family commutes. Successive restriction
to invariant eigenspaces gives a common orthonormal eigenbasis for
the commuting real symmetric matrices. In this basis let $k_{xj}$
denote their diagonal entries and write $v=\sum_j e_j\otimes v_j$.
Compressing \eqref{eq:cert} by the map $e_j\mapsto e_j\otimes v_j$
and setting $s_o(j)=\langle r_o,e_j\otimes v_j\rangle$, we obtain
\begin{equation}\tag{C}\label{eq:compression}
\begin{aligned}
 \sum_j s_o(j)&=1,\\
 \sum_o W(d,o)s_os_o^\top&\preceq\diag(m(d,\cdot)),\\
 m((x,y),j)&=k_{xj}\,v_j^\top L_yv_j.
\end{aligned}
\end{equation}
The $s_o(j)$ may have either sign. The $m(d,j)$ are nonnegative
and sum to one by normalization. For each $j$ they factor in $x,y$.
Thus $m$ is a law on $D^n,J$ under which $X^n$ and $Y^n$ are
conditionally independent given $J$. Dependence within each word
is unrestricted. Interchanging the terminals gives the same
conclusion when Bob's factors commute.

For a test $T$ generated from $d$ by any channel $K(t\given d)$,
let $W_{TO}$ and $m_{TJ}$ denote the induced tables. For any
nonnegative table $p$ on $T,F$, define
\[
 \mathcal A(p)=\sum_f\left(\sum_t\sqrt{p(t,f)}\right)^2 .
\]
We shall show that
\begin{equation}\tag{D}\label{eq:compare}
 \mathcal A(W_{TO})\le\mathcal A(m_{TJ}).
\end{equation}
We multiply \eqref{eq:compression} by $K(t\given d)$ and sum over $d$.
For any $t,t'$ the symmetric matrix
\[
 \sum_o\sqrt{W_{TO}(t,o)W_{TO}(t',o)}\,s_os_o^\top
\]
completes a positive semidefinite matrix with diagonal blocks
$\diag(m_{TJ}(t,\cdot))$ and $\diag(m_{TJ}(t',\cdot))$. This follows
by stacking the weighted $s_o$ as in Lemma~\ref{lem:affinity}. The
geometric mean of both diagonal blocks has diagonal entries
$\sqrt{m_{TJ}(t,j)m_{TJ}(t',j)}$. By extremality it
dominates the off-diagonal block. For zero entries we add a positive
multiple of the identity and pass to the limit. Evaluating on the
all-ones vector and using $\sum_j s_o(j)=1$ gives
\[
 \sum_o\sqrt{W_{TO}(t,o)W_{TO}(t',o)}
 \le \sum_j\sqrt{m_{TJ}(t,j)m_{TJ}(t',j)} .
\]
Summing over $t,t'$ proves \eqref{eq:compare}. In particular, $K$
may depend on the joint input even when neither terminal alone
can generate the test output.

\subsection{An entropy formula for the comparison}

For any nonzero finite nonnegative table $p$ on $T,F$ we have
\begin{equation}\tag{E}\label{eq:variational}
 \log\mathcal A(p)
   =\max_q\{H_q(T\given F)-D(q\Vert p)\},
\end{equation}
where $q$ ranges over probability laws. Omitting empty columns, we set
$a_f=\sum_t\sqrt{p(t,f)}$ and define $\pi_f(t)=\sqrt{p(t,f)}/a_f$,
$\rho(f)=a_f^2/\mathcal A(p)$. Direct expansion gives
\[
\begin{aligned}
 H_q(T\given F)-D(q\Vert p)
 &=\log\mathcal A(p)-D(q_F\Vert\rho)\\
 &\quad-2\sum_f q_F(f)D(q_{T\mid f}\Vert\pi_f).
\end{aligned}
\]
The indicated marginal and conditionals attain the maximum even when
$p$ has mass less than one. For any extension $p_{DTF}$ we may include
$D$ in the maximizing law and the divergence, leaving the entropy term
unchanged. By the chain rule, using the reference conditional law of
$D$ given $T,F$ incurs no additional divergence.

For the one-copy test $T=(V,U)$ in \eqref{eq:test}, the eight-letter
kernel is
\[
 K_1((v,s)\given d)=\frac{1+s\Phi_v(d)/4}{8},
       \qquad v\in\{1,2\}^2,\quad s\in\{-1,1\}.
\]
For $K=K_1^{\otimes n}$ we denote the output by $T^n$. Under $P_0^n$
it is uniform on $8^n$ letters and independent of $Z^n$. In
\eqref{eq:variational} for $W_{T^nO}$ we include the input and use the
law $(P_0^n)^O K$, drawing the test independently of $O$ given the
input. The divergence to $WK$ is exactly $D((P_0^n)^O\Vert W)$. Taking
$T^n$ as a single test with constant conditioning variable in
\eqref{eq:aux} gives
\[
 H(T^n\given O)=3n-I(T^n:O)\ge3n-\Delta(O,Z^n).
\]
The desired lower bound is immediate for infinite cost. For finite
cost, \eqref{eq:compare} and \eqref{eq:variational} yield
\begin{equation}\tag{F}\label{eq:blockcost}
 D((P_0^n)^O\Vert W)+\Delta(O,Z^n)
   \ge 3n-\log\mathcal A(m_{T^nJ}) .
\end{equation}

\subsection{A single-coordinate cost}

For any law $q$ of one input pair $D=(X,Y)$ and one test letter $T$,
the reference $q_D K_1$ samples $D$ and applies the specified test. We
set
\[
 i=I_q(X:Y),\qquad t=D(q_{DT}\Vert q_D K_1),\qquad a=3-H_q(T).
\]
We claim that
\begin{equation}\tag{G}\label{eq:localcost}
 i+t+a\ge \frac{(1/16)^4}{1074}>2b.
\end{equation}
To see this, let $u$ be uniform on the eight letters and let
$\widehat q_T=(q_D K_1)_T$. Summing the absolute differences over
both signs for each entry gives
\[
 \norm{\E_q\Phi}_{\mathrm F}
 \le \sum_v|\E_q\Phi_v|
 =16\norm{\widehat q_T-u}_1
 \le16\bigl(\sqrt{2t}+\sqrt{2a}\bigr).
\]
For the last step we insert $q_T$ in the triangle inequality.
Marginalization gives $D(q_T\Vert\widehat q_T)\le t$, and
$D(q_T\Vert u)=a$, so the divergence bound of
Section~\ref{sec:contrast} applies. Substitution in
\eqref{eq:posterior} and Cauchy--Schwarz give
\[
 (1/16)^4\le(50+512+512)(i+t+a).
\]
Since $50+512+512=1074<2^{11}$, we obtain \eqref{eq:localcost}.
The inequality holds for each conditional law and hence also
after averaging over the conditioning variable.

\subsection{A linear lower bound on the block cost}

\begin{proof}[Proof of Theorem~\ref{thm:comm}]
We sum the local bounds without assuming independence under the
optimizing law. By \eqref{eq:variational} with the input included, the
right side of \eqref{eq:blockcost} is the infimum, over all laws $q$
of $D^n,T^n,J$, of
\[
 L=3n-H_q(T^n\given J)+D(q\Vert mK),
\]
where $mK$ extends the law $m$ of $D^n,J$ by the product test.
For any such law with finite $L$, we evaluate all subsequent
entropies under $q$ and set
\[
 A=3n-H(T^n\given J),\qquad C=I(X^n:Y^n\given J),\qquad
 E=D(q\Vert q_{D^nJ}K).
\]
By the chain rule, $L\ge A+C+E$. Indeed,
$D(q\Vert mK)=E+D(q_{D^nJ}\Vert m)$. For each $J$, the divergence
to the conditional product in $m$ equals the mutual information
plus the two marginal divergences. The divergence between the $J$
marginals is also nonnegative. No independence is required of $q$.

Starting with $F$ empty, we adjoin a coordinate $i\notin F$ whenever
\[
 I(X_i:Y_i\given J,D_F)\ge b .
\]
By the chain rule in Section~\ref{sec:deletion}, each deletion
reduces the residual conditional mutual information by at least $b$.
Thus the final size $k=|F|$ satisfies $kb\le C$. With $H_0=(J,D_F)$,
we bound two sums over the coordinates outside $F$.

First, each entropy deficit is nonnegative. Subadditivity and the
nine-letter alphabet of each input pair give
\[
 \sum_{i\notin F}\bigl(3-H(T_i\given H_0)\bigr)
 \le3n-H(T^n\given J,D_F)
 \le A+H(D_F)\le A+4k .
\]
For the second sum, let
\[
 e_i=\E_q D\bigl(q_{T_i\mid D_i,H_0}\Vert K_1(\cdot\given D_i)\bigr).
\]
With full conditioning on $D^n,J$, the corresponding divergences sum
to at most $E$. Indeed, expanding the product reference gives a sum of
cross-entropies minus $H(T^n\given D^n,J)$. Subtracting the individual
conditional entropies instead can only reduce this difference. By
convexity, reducing the conditioning to $D_i,H_0$ can only decrease
each divergence. Thus $\sum_{i\notin F}e_i\le E$.

We apply \eqref{eq:localcost} conditionally on $H_0$ and average. By
the stopping rule the averaged mutual information is less than $b$ for
each remaining coordinate. Summing gives
\[
 (n-k)b\le A+E+4k .
\]
The mutual information $C$ used to bound the number of deletions
already enters $L$. Thus $A+E\le L-C$ and $kb\le C$ give
\[
 nb\le L-C+(4+b)C/b=L+4C/b\le(1+4/b)L .
\]
In particular, $L\ge nb^2/(4+b)\ge nb^2/(4+2b)=n\gamma$, including
the case $k=n$. This holds for every law in the infimum and every
candidate in \eqref{eq:blockcost}. Finally, $4+2b<8$ gives
$\gamma>2^{-59}$.
\end{proof}

\section{Exponential rank for unrestricted certificates}\label{sec:rank}

Rescaling a low-rank certificate gives a commuting one at a controlled
cost. Its input marginal yields a stronger estimate independent of the
commuting obstruction. At zero cost we determine the minimum rank
exactly.
For any candidate on $P_0^n$, let $c$ denote
its total cost before division by $n$,
\[
 c=D((P_0^n)^O\Vert W)+\Delta(O,Z^n).
\]
In orthonormal product bases reshape the vector $v$ of
\eqref{eq:cert} into a rectangular matrix. Write $r$ for its rank,
which is independent of the chosen local bases.

\begin{theorem}[Rank bound]\label{thm:rank}
For every unrestricted candidate, with $\gamma$ as in \eqref{eq:floor},
\begin{equation}\tag{H}\label{eq:rank}
 c+\log_2 r\ge n\gamma .
\end{equation}
In particular,
\[
 \frac{c}{n}\le\frac{\gamma}{2}
 \quad\Longrightarrow\quad r\ge 2^{n\gamma/2}.
\]
Both local dimensions satisfy the same lower bound in this regime.
\end{theorem}

\begin{proof}
We first reduce the local dimensions. Normalization gives $v\ne0$. The
column and row spaces of the reshaped matrix have dimension $r$ and
their tensor product contains $v$. We compress each local factor to
the corresponding space and project each readout orthogonally onto the
product. Compression preserves the matrix inequality and, since $v$
lies in the product, all scalar identities. Both local dimensions now
equal $r$.

On Alice's compressed space let $K=\sum_x K_x$, where the sum is
over words. Positivity implies that each $K_x$ vanishes on $\ker K$.
On the support of $K$ we set
\[
 t_x=\tr(K^{-1/2}K_xK^{-1/2}),\qquad
 h=\sum_x t_x=\rank K\le r .
\]
Normalization implies $h\ge1$. Since the largest eigenvalue of a
positive semidefinite matrix is at most its trace, $K_x\preceq t_xK$,
also on the kernel. We therefore set
\[
 K'_x=(t_x/h)K,\qquad W'=W/h .
\]
The new Alice factors commute and have the same sum. Moreover,
\[
 \sum_o W'(x,y,o)r_or_o^\top
 \preceq h^{-1}K_x\otimes L_y\preceq K'_x\otimes L_y .
\]
Thus \eqref{eq:cert} still holds, including normalization. The
auxiliary channel and all other data remain unchanged. For finite
cost, division of the reference by $h$ increases the divergence by
exactly $\log_2 h$. Theorem~\ref{thm:comm} applied to the new
candidate gives $n\gamma\le c+\log_2 h\le c+\log_2 r$. The bound
is immediate for infinite cost. The rank and dimension bounds
follow.
\end{proof}

\paragraph{A bound from the input marginal.}
The replacement in the proof also gives a direct estimate for any
finite source $P$. The new scalar table is the product $\alpha\otimes
\beta$ with $\alpha(x)=t_x/h$ and $\beta(y)=v^\top(K\otimes L_y)v$.
Both factors have mass one. Since this product dominates the input
marginal of $W/h$, the divergence chain rule gives
\[
\begin{aligned}
 D((P^n)^O\Vert W)+\log_2 r
 &\ge D((P^n)^O\Vert W/h)\\
 &\ge D(P_{XY}^n\Vert\alpha\otimes\beta)
 \ge n I_P(X:Y).
\end{aligned}
\]
This is a version of the mutual information bound for positive
semidefinite rank~\cite{LW} with a divergence cost. Adding the
penalty gives $c+\log_2 r\ge nI_P(X:Y)+\Delta(O,Z^n)$, where
$c$ is the total cost for $P^n$. Thus for $\log_2 r=o(n)$
the lower limit of the normalized costs is at least $I_P(X:Y)$.
Rank one attains this value at every length. For a constant $O=o$,
the scalars $v=r_o=1$, $K_x=P_X^n(x)$, $L_y=P_Y^n(y)$ and
$W(x,y,o)=K_xL_y$ give zero penalty and divergence $nI_P(X:Y)$.
On the first example $I_{P_0}(X:Y)\ge\Psi(P_0)>\gamma$.

\paragraph{Exact rank at zero cost.}
On $P_0^n$ the minimum rank at $c=0$ is $2^n$. Tensoring the
certificate of Section~\ref{sec:source} attains this value since
the reshaped vector is the identity of order $2^n$. To prove the
reverse inequality we recover the algebra of the two local
matrices from the observer moments. Related dimension arguments
using anticommuting matrices occur in the study of correlation
matrices~\cite{PV}.

Suppose $c=0$. Since $W$ has mass at most one, zero divergence
forces $W=(P_0^n)^O$ and hence $M=(P_{0,XY})^n$. For each word
pair the positive semidefinite slack in \eqref{eq:cert} has zero
quadratic form on $v$, so it annihilates $v$. Consequently
\[
 (K_x\otimes L_y)v=\sum_o W(x,y,o)r_o .
\]
For every real function $g$ of the input words with
$\E[g\given Z^n]=0$ we also have $\E[g\given O]=0$. Indeed a
binary test with conditional mean $\lambda g$ for sufficiently
small $\lambda>0$ is independent of $Z^n$, hence of $O$ because
$\Delta(O,Z^n)=0$. Multiplying the vector identity by $g(x,y)$
and summing therefore gives zero.

With $K=\sum_x K_x$ and $L=\sum_y L_y$ for the original certificate,
work on their supports and put
\[
 E_x=K^{-1/2}K_xK^{-1/2},\qquad F_y=L^{-1/2}L_yL^{-1/2},
 \qquad \xi=(K^{1/2}\otimes L^{1/2})v .
\]
The two families each sum to the identity and $\norm{\xi}=1$.
As each factor vanishes on the kernel of its sum, applying
$K^{-1/2}\otimes L^{-1/2}$ to the preceding zero sum gives
\[
 \sum_{x,y}g(x,y)(E_x\otimes F_y)\xi=0
 \quad\text{whenever}\quad \E[g\given Z^n]=0 .
\]
For $1\le k\le n$ and $i=1,2$ define
\[
 A_{ki}=d^{-1}\sum_x f_i(x_k)E_x,\qquad
 B_{ki}=d^{-1}\sum_y f_i(y_k)F_y,\qquad d=1/16 .
\]
The two conditional means of $f(X)$ and $f(Y)$ given $Z=(s,t)$
both equal $2d(s,t)^\top$ by \eqref{eq:source} and duality.
Their difference in coordinate $k$ thus gives
$(A_{ki}\otimes I)\xi=(I\otimes B_{ki})\xi$.
Writing $\xi$ as a coefficient matrix $V$ with Alice indexing the
rows, we obtain $A_{ki}V=VB_{ki}^\top$. Hence every $A_{ki}$
preserves the nonzero column space $\mathcal H$ of $V$, whose
dimension is at most $r$ since the two local square roots cannot
increase rank.

In the zero sum, a product $f_i(x_k)f_j(y_l)/d^2$ contributes
$(A_{ki}A_{lj}\otimes I)\xi$ by the preceding identity.
For $k=l$, applying \eqref{eq:moment} entrywise therefore gives
on $\mathcal H$
\[
 A_{ki}A_{kj}+A_{kj}A_{ki}=2\mathbf{1}_{\{i=j\}}I .
\]
Indeed, $(D\otimes I)\xi=0$ means exactly that $D$ vanishes on
$\mathcal H$. For $k\ne l$, conditional independence across copies
and equality of the two conditional means give zero conditional
mean given $Z^n$ to
$f_i(X_k)f_j(Y_l)-f_j(X_l)f_i(Y_k)$. Thus $A_{ki}$ commutes with
$A_{lj}$ on $\mathcal H$.

The commuting symmetric involutions $A_{k1}$ have a common
eigenvector in $\mathcal H$. Each $A_{k2}$ is invertible there
and reverses exactly the $k$th eigenvalue sign. All $2^n$ sign
patterns occur in mutually orthogonal eigenspaces, proving
$r\ge\dim\mathcal H\ge2^n$. Exponential rank is compatible with a
short description. The one-copy factors and $n$ specify the tensor
powers completely.

\section{Consequences for approximation and open questions}\label{sec:open}

At every block length $n$ the first example satisfies
\[
 G_n(P_0)/n=0,\qquad \Psi(P_0^n)/n\ge1/23330816 .
\]
Thus running minima of certified upper estimates for the normalized
auxiliary objectives cannot converge to $S(P_0)$, even with
arbitrarily precise finite optimizations. For $Q$, every such estimate
exceeds capacity by more than $2^{-25}$ despite the positive
one-sample score and invertible pair tables. Combining
Theorems~\ref{thm:combined} and~\ref{thm:comm} with the diagonal
reference of Lemma~\ref{lem:diagonal} gives
\[
 S(P_0)=C_\infty(P_0)=0
   <\gamma\le\Ccomm^\infty(P_0)\le B(P_0).
\]
Thus a positive gap remains if either local family must commute,
even with arbitrary dimensions, a change of observation and a
divergence cost.

For rational $P$ a uniform procedure also gives increasing lower
estimates of $S(P)$. We enumerate all block lengths, finite discussion
trees, finite output sets and rational distributions on local
strategies. For a fixed tree and finite alphabets, a private tape
specifies a deterministic plan with a message at every local word and
applicable prefix and an output at each applicable leaf. There are
finitely many such plans. The tapes induce independent distributions
on them, and rational distributions are dense in both simplices. For
fixed plans the joint masses vary continuously with the two mixing
laws. The score is continuous as a difference of finite entropies. The
entropy bounds of Section~\ref{sec:penalty} give rational lower
estimates of $g_n/n$. Starting at zero and refining each estimate
successively, we obtain running maxima converging to $S(P)$ by
Proposition~\ref{prop:scores}.

Two questions remain open. Does $C_\infty(P)=S(P)$ hold for every
finite source? Is $S(P)$ uniformly Turing computable from a rational
source law and a requested rational accuracy? To establish the first
assertion on rational inputs, it remains to show that for every
rational $P$ and every rational $\varepsilon>0$ there exist a block
length $n$, a finite channel $O$ and a certificate \eqref{eq:cert}
such that
\[
 D((P^n)^O\Vert W)+\Delta(O,Z^n)<n\bigl(S(P)+\varepsilon\bigr).
\]
This would imply computability. The lower estimates and the upper
estimates of Theorem~\ref{thm:effective} could then be computed
together until their difference falls below the requested accuracy.

The proof of \eqref{eq:affinity} converts a certificate into a bound
valid for all protocols. The converse construction, from a bound to a
certificate with arbitrarily small slack, remains open. The commuting
obstruction rules out one restriction on this construction. It neither
excludes general noncommuting certificates nor establishes
undecidability. We obtain no uniform modulus of convergence for the
protocol scores.

\appendix
\section{Exact finite verification}\label{sec:verification}

The accompanying program \texttt{verify.py} uses only the Python
standard library. All checks use integers and exact fractions and
remain active under interpreter optimization. The following list
relates each check to the corresponding argument.

\begin{itemize}
\item The program constructs all 36 atoms of \eqref{eq:source}, the
marginals, local matrices and four readouts. It checks all 15 nonempty
principal minors of each of the nine slack matrices in
\eqref{eq:cert}, their common null vector $v$ and a positive minor of
order three for each matrix. It also checks local positive
definiteness and noncommutation.

\item An independent check of \eqref{eq:affinity} covers
$19^4=130321$ quadruples of weights. Every nonzero vector in
$\{0,1,2\}^3$ is proportional to one with an entry equal to one.
There are $3^3-2^3=19$ such representatives. For the integer slices
in Section~\ref{sec:intro}, the program bounds each square root
$\sqrt a$ from above by $2^{-56}\lceil\sqrt{2^{112}a}\rceil$ using
integer square roots. It compares the square of the sum of these
bounds with the exact crossed product.

\item On each observer slice the program sums the four contrasts
and checks both test signs. For two copies it verifies the mean
and norm comparisons of Section~\ref{sec:convex} for three
nonproduct filters and two functions on each of the nine input
rows. It also checks the rational constants in \eqref{eq:localcost}
and \eqref{eq:floor}.

\item Independently of the readouts, the program constructs both
tilted channels for each filter. It evaluates the Hessian of
$\varphi$ scaled by $\ln 2$ in the tangent basis $e_i-e_9$,
$1\le i\le8$, at the uniform prior and at $(1,2,\ldots,9)/45$.
All $6(2^8-1)=1530$ nonempty principal minors are nonnegative.

\item The check of \eqref{eq:deletion} uses $\psi=1$,
$1\le n\le64$ and $b=i/8$ for $0\le i\le8n$. The $16704$
comparisons use the weaker factor $5/8$ since the exponential
series gives $e>8/3$. The integral argument covers every real
penalty and every block length.

\item Finally, the program verifies the degraded law, its conditional
product reference, the three integer entropy comparisons, the
perturbation estimates, all $1728$ atoms of \eqref{eq:Q} and the
determinants of all three rational pair tables.
\end{itemize}

These computations verify finite identities and inequalities.
The proofs establish the assertions for all protocols, block
lengths, auxiliary channels and real certificates.

\section*{Formalization}
The accompanying Lean~4 archive
\texttt{gohari-anantharam-bs-refutation-lean4.tar.gz}
formalizes all numbered theorems, propositions and
lemmas in this paper. These include the operational score
formula, the strict separations for both rational sources,
the computable upper estimates, the commuting obstruction
and the exponential rank bound of Theorem~\ref{thm:rank}.
The archive's \texttt{SCOPE.md} identifies the corresponding
Lean statements and their hypotheses. The additional
input-marginal estimate and the exact minimum rank at zero
cost are proved in Section~\ref{sec:rank} of the manuscript.
The companion \texttt{verify.py} checks the finite arithmetic.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}

\bibitem{GA}
A.~A.~Gohari and V.~Anantharam,
\href{https://doi.org/10.1109/TIT.2010.2050832}{Information-theoretic
key agreement of multiple terminals---Part~I},
\emph{IEEE Transactions on Information Theory} \textbf{56} (2010),
no.~8, 3973--3996.

\bibitem{Thesis}
A.~A.~Gohari,
\href{https://www2.eecs.berkeley.edu/Pubs/TechRpts/2010/EECS-2010-115.html}{\emph{Results
and Techniques in Multiuser Information Theory}},
Ph.D. dissertation, University of California, Berkeley,
Tech. Rep. UCB/EECS-2010-115, 2010.

\bibitem{MW}
U.~M.~Maurer and S.~Wolf,
\href{https://doi.org/10.1109/18.748999}{Unconditionally secure key
agreement and the intrinsic conditional information},
\emph{IEEE Transactions on Information Theory} \textbf{45} (1999),
no.~2, 499--514.

\bibitem{RW}
R.~Renner and S.~Wolf,
\href{https://doi.org/10.1007/3-540-39200-9_35}{New bounds in
secret-key agreement: The gap between formation and secrecy extraction},
in \emph{Advances in Cryptology---EUROCRYPT 2003},
Lecture Notes in Computer Science \textbf{2656}, Springer, 2003,
562--577.

\bibitem{AG}
H.~Abin and A.~Gohari,
\href{https://doi.org/10.1109/TIT.2026.3691758}{On the source model
key agreement problem},
\emph{IEEE Transactions on Information Theory} \textbf{72} (2026),
no.~8, 5317--5334.
Numbering follows \href{https://arxiv.org/abs/2502.00294v3}{arXiv:2502.00294v3}.

\bibitem{PGR}
J.~Pauwels, N.~Gisin and R.~Renner,
\href{https://doi.org/10.1103/7b2s-gxy3}{Bipartite bound information exists},
accepted, \emph{Physical Review Letters} (2026),
\href{https://arxiv.org/abs/2607.25838}{arXiv:2607.25838}.

\bibitem{ITC}
Information Theory Collaboration,
\href{https://infotheorycollab.github.io/papers/secret-key-rank-two-eavesdropper.html}{Secret-Key
Agreement Against Rank-Two Eavesdroppers: Test and Non-Activation},
preprint, December~22, 2026.
Abstract deposited December~30, 2026,
\href{https://doi.org/10.5281/zenodo.25778855}{doi:10.5281/zenodo.25778855}.

\bibitem{GGK}
A.~Gohari, O.~G\"unl\"u and G.~Kramer,
\href{https://doi.org/10.1109/TIT.2020.2990750}{Coding for positive
rate in the source model key agreement problem},
\emph{IEEE Transactions on Information Theory} \textbf{66} (2020),
no.~10, 6303--6323.
Numbering follows \href{https://arxiv.org/abs/1709.05174v7}{arXiv:1709.05174v7}.

\bibitem{BSP}
H.~Boche, R.~F.~Schaefer and H.~V.~Poor,
\href{https://doi.org/10.1109/ICASSP.2019.8683122}{On the computability
of the secret key capacity under rate constraints},
in \emph{Proceedings of the 2019 IEEE International Conference on
Acoustics, Speech and Signal Processing (ICASSP)}, 2019, 2427--2431.

\bibitem{TBS}
N.~Tavangaran, H.~Boche and R.~F.~Schaefer,
\href{https://doi.org/10.1109/TIFS.2016.2611484}{Secret-key generation
using compound sources and one-way public communication},
\emph{IEEE Transactions on Information Forensics and Security}
\textbf{12} (2017), no.~1, 227--241.

\bibitem{TBSicc}
N.~Tavangaran, H.~Boche and R.~F.~Schaefer,
\href{https://doi.org/10.1109/ICC.2017.7996617}{Secret-key capacity
of infinite compound sources with communication rate constraint},
in \emph{Proceedings of the 2017 IEEE International Conference on
Communications (ICC)}, 2017, 1--6.

\bibitem{PW}
W.~Pusz and S.~L.~Woronowicz,
\href{https://doi.org/10.1016/0034-4877(75)90061-0}{Functional
calculus for sesquilinear forms and the purification map},
\emph{Reports on Mathematical Physics} \textbf{8} (1975),
no.~2, 159--170.

\bibitem{Ando}
T.~Ando,
\href{https://doi.org/10.1016/0024-3795(79)90179-4}{Concavity of
certain maps on positive definite matrices and applications to
Hadamard products},
\emph{Linear Algebra and its Applications} \textbf{26} (1979), 203--241.

\bibitem{Bhatia}
R.~Bhatia,
\href{https://press.princeton.edu/books/ebook/9781400827787/positive-definite-matrices-pdf}{\emph{Positive
Definite Matrices}}, Princeton University Press, 2007.

\bibitem{LW}
T.~Lee, Z.~Wei and R.~de~Wolf,
\href{https://doi.org/10.1007/s10107-016-1052-0}{Some upper and lower
bounds on PSD-rank},
\emph{Mathematical Programming} \textbf{162} (2017), nos.~1--2, 495--521.

\bibitem{PV}
A.~Prakash and A.~Varvitsiotis,
\href{https://doi.org/10.1080/03081087.2018.1529136}{Correlation matrices,
Clifford algebras, and completely positive semidefinite rank},
\emph{Linear and Multilinear Algebra} \textbf{68} (2020), no.~5, 1039--1056.

\end{thebibliography}
\end{document}